\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\Z}{\mathbb Z}
\newcommand{\cS}{\mathcal S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cY}{\mathcal Y}
\newcommand{\Aut}{\mathfrak A}
\newcommand{\het}{\operatorname{ht}}
\newcommand{\low}{\operatorname{low}}
\newcommand{\high}{\operatorname{high}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\one}{\mathbf 1}
\newcommand{\spn}[1]{\langle #1\rangle}
\newcommand{\file}[1]{\texttt{#1}}
\newcommand{\bs}{\backslash}

\title[Artin groups of types $F_4$ and $H_4$]{The Artin groups of types $F_4$ and $H_4$\\ are not commensurable}
\author{Chris Ozols}
\date{December 24, 2026}

\begin{document}

\begin{abstract}
We prove that no subgroup of finite index in the Artin group of type $H_4$ embeds in the Artin group of type $F_4$. In particular, the two groups are not commensurable. This answers Problem 21.128 of the Kourovka Notebook, posed by I.~Soroko. The proof uses a coloring of group elements by three colors. Such a coloring exists for type $F_4$, by an analysis of flats in the dual Garside structure and a small finite computation, and it does not exist for type $H_4$. That the two groups are not commensurable has also been proved in Lean~4. The proof was found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}

Two groups $G_1$ and $G_2$ are \emph{commensurable} if there are subgroups of finite index $H_1\le G_1$ and $H_2\le G_2$ with $H_1\cong H_2$. The indices of $H_1$ and $H_2$ need not be equal. For a Coxeter graph $\Gamma$ of spherical type let $A[\Gamma]$ be the corresponding Artin group. Thus $A[F_4]$ and $A[H_4]$ are generated by $s_1,s_2,s_3,s_4$, subject to one relation $s_is_js_i\cdots=s_js_is_j\cdots$ with $m_{ij}$ letters on each side for each pair $i<j$. Here $m_{ij}=2$ if $j-i\ge2$, and
\[
 (m_{12},m_{23},m_{34})=(3,4,3)\ \text{ for }F_4,\qquad (m_{12},m_{23},m_{34})=(5,3,3)\ \text{ for }H_4 .
\]
Problem 21.128 of the Kourovka Notebook~\cite{Kou}, posed by I.~Soroko, recalls the definition of commensurability and continues as follows.
\begin{quote}
Let $A[F_4]$ and $A[H_4]$ denote the Artin groups of spherical types $F_4$ and $H_4$, respectively. Are these two groups commensurable? This is the most difficult case in the classification of Artin groups of spherical type up to commensurability.
\end{quote}
The answer is no.

\begin{theorem}\label{thm:main}
No subgroup of finite index in $A[H_4]$ is isomorphic to a subgroup of $A[F_4]$. In particular, $A[F_4]$ and $A[H_4]$ are not commensurable.
\end{theorem}

The first statement does not restrict the index of the image. We do not know whether a subgroup of finite index in $A[F_4]$ can embed in $A[H_4]$, or whether the two groups are quasi-isometric.

\subsection*{Background}
Cumplido and Paris~\cite{CP} studied commensurability of Artin groups of spherical type. They proved that two such groups are commensurable if and only if their irreducible components are commensurable in pairs, for a suitable numbering, and that commensurable groups have the same rank. They showed as well that two irreducible groups are commensurable if and only if their quotients by the centers are commensurable~\cite[Proposition~3.1(3)]{CP} (Proposition~6 in the preprint). They also determined which irreducible groups are commensurable with $A[A_n]$ for each $n$. This left the six pairs $(D_4,F_4)$, $(D_4,H_4)$, $(F_4,H_4)$, $(D_6,E_6)$, $(D_7,E_7)$ and $(D_8,E_8)$. Soroko~\cite{Sor} showed that $A[D_4]$ is commensurable neither with $A[F_4]$ nor with $A[H_4]$, and noted that the pair $(F_4,H_4)$ was still open. Together with these results, Theorem~\ref{thm:main} completes the classification up to commensurability of the Artin groups of spherical type whose irreducible components have rank at most five. As far as we know, the pairs $(D_n,E_n)$ with $n=6,7,8$ are open.

The proofs in \cite{CP} and \cite{Sor} use the fact that, for one of the two groups, the abstract commensurator of the quotient by the center is an extended mapping class group. No such description seems to be known for $F_4$ or $H_4$, and we do not use one.

\subsection*{Outline}
In Section~\ref{sec:colorings} we consider families of nine group elements, indexed by the diagonals of a hexagon, in which two elements commute if the diagonals do not cross, and have no commuting powers if the diagonals cross. We call a group \emph{colorable} if its elements can be colored with three colors such that in each of these families any two elements that belong to noncrossing short diagonals have different colors. This property passes from a group to every group that has a subgroup of finite index embedded in it. So it suffices to show that $A[H_4]$ is not colorable and that $A[F_4]$ is.

The first part is short (Section~\ref{sec:H4}). The full twists of the standard parabolic subgroups of $A[H_4]$ corresponding to nonempty proper intervals of the Coxeter graph form such a family. The generators $s_1,s_2,s_3$ are conjugate in the subgroup that they generate, because the labels $5$ and $3$ are odd. We show that this forces two colors to be equal that should be different. In $A[F_4]$ the generators $s_2$ and $s_3$ are not conjugate.

The rest of the paper is about $A[F_4]$. We use the dual Garside structure of Bessis~\cite{Bes}, which makes $A[F_4]$ a lattice with an automorphism $v\mapsto v\delta$ (Section~\ref{sec:dual}). Three commuting elements $a,b,c$ that are independent modulo the center generate, together with $\delta$, an action of $\Z^4$ on this lattice, and we show that there is an invariant sublattice isomorphic to $\Z^4$ on which $a,b,c$ act as translations (Sections~\ref{sec:cone} and~\ref{sec:grid}). If two elements with no commuting powers both commute with $a$ and $b$, then there are two coordinates $i\ne j$ such that the vectors $x,y\in\Z^4$ by which $a$ and $b$ translate satisfy $x_i=x_j$ and $y_i=y_j$, and we can describe how the sublattice branches (Section~\ref{sec:walls}). We deduce that the elements that belong to short diagonals translate, up to a power of $\delta$, in the direction of a single coordinate axis (Section~\ref{sec:triangles}). After multiplication by a power of $\delta$, and inversion if necessary, such an element acts by translation along a family of invariant lines, and the labels along these lines give its color, once we know that they form one of two simple patterns (Section~\ref{sec:colors}). That they do is proved in Section~\ref{sec:finite} by a finite computation with the $105$ noncrossing partitions of type $F_4$. The program is an ancillary file of this paper; see Section~\ref{sec:program}.

\subsection*{Conventions}
We write $e_1,\dots,e_4$ for the standard basis of $\Z^4$ and $\one=(1,1,1,1)$. We order $\Z^4$ coordinatewise, and $\vee$ and $\wedge$ denote the join and the meet in any lattice.

\section{Colorings}\label{sec:colorings}

\begin{definition}
Two elements $x,y$ of a group are \emph{apart} if $x^n$ and $y^n$ do not commute for any $n\ge1$.
\end{definition}

If $x$ and $y$ are apart, then $x^m$ and $y^n$ do not commute for any nonzero integers $m,n$, since otherwise $x^{mn}$ and $y^{mn}$ would commute.

Let $0,1,\dots,5$ be the vertices of a convex hexagon in cyclic order. The hexagon has nine diagonals. The six \emph{short} diagonals $\{i,i+2\}$ cut off a triangle, and the \emph{long} ones are $\{0,3\},\{1,4\},\{2,5\}$. Two distinct diagonals \emph{cross} if they meet in an interior point of both. We write the short diagonals as $D_i=\{i,i+2\}$, with indices modulo $6$. Then $D_i$ crosses $D_{i-1}$ and $D_{i+1}$ and no other short diagonal.

\begin{definition}
A \emph{hexagonal family} in a group $G$ is a family $(a_D)$ of elements of $G$, indexed by the nine diagonals $D$, such that $a_D$ and $a_E$ commute if $D$ and $E$ do not cross, and are apart if $D$ and $E$ cross. A \emph{coloring} of $G$ is a map $k\colon G\to\{0,1,2\}$ such that $k(a_D)\ne k(a_E)$ for every hexagonal family $(a_D)$ in $G$ and all short diagonals $D\ne E$ that do not cross. We call $G$ \emph{colorable} if it has a coloring.
\end{definition}

A coloring $k$ is not required to be compatible with the group structure in any way.

\begin{lemma}\label{lem:transfer}
Let $G$ and $H$ be groups. Suppose that $H$ is colorable and that some subgroup $U$ of finite index in $G$ embeds in $H$. Then $G$ is colorable.
\end{lemma}

\begin{proof}
Let $f\colon U\to H$ be injective and let $k$ be a coloring of $H$. Let $V\le U$ be a normal subgroup of $G$ of finite index $m$. Then $g^m\in V$ for all $g\in G$, and we can define $k'(g)=k(f(g^m))$. If $(a_D)$ is a hexagonal family in $G$, then $(f(a_D^m))$ is a hexagonal family in $H$. Hence $k'$ is a coloring of $G$.
\end{proof}

\begin{lemma}\label{lem:matching}
Let $k$ be a coloring of $G$, let $(a_D)$ be a hexagonal family in $G$, and write $k_i=k(a_{D_i})$. Then either $k_0=k_1$, $k_2=k_3$, $k_4=k_5$, or $k_1=k_2$, $k_3=k_4$, $k_5=k_0$, but not both. In particular
\[
 k_1=\begin{cases}k_0&\text{if }k_2=k_3,\\k_2&\text{if }k_2\ne k_3,\end{cases}\qquad\text{and}\qquad
 k_1=\begin{cases}k_2&\text{if }k_5=k_0,\\k_0&\text{if }k_5\ne k_0.\end{cases}
\]
\end{lemma}

\begin{proof}
Two short diagonals of the same color cross. Three short diagonals cannot cross in pairs. So each color occurs at most twice, and hence exactly twice, on two consecutive diagonals $D_i,D_{i+1}$. This gives the two cases. They exclude each other, since $k_0=k_1=k_2$ is impossible.
\end{proof}

\section{\texorpdfstring{$A[H_4]$}{A[H4]} is not colorable}\label{sec:H4}

Let $s_1,\dots,s_4$ be the standard generators of $A=A[H_4]$. We index the diagonals $\{i-1,j+1\}$ of the hexagon by the intervals $[i,j]$ with $1\le i\le j\le4$ and $[i,j]\ne[1,4]$. Two diagonals cross if and only if neither interval contains the other and their union is an interval. For each interval let $h$ be the Coxeter number of the subgraph spanned by $s_i,\dots,s_j$, and put $a_{[i,j]}=(s_i\cdots s_j)^h$. So
\begin{equation}\label{eq:family}
\begin{gathered}
 a_{D_0}=s_1^2,\qquad a_{D_1}=s_2^2,\qquad a_{D_2}=s_3^2,\qquad a_{D_3}=s_4^2,\\
 a_{D_4}=(s_1s_2s_3)^{10},\qquad a_{D_5}=(s_2s_3s_4)^{4},\\
 a_{\{0,3\}}=(s_1s_2)^5,\qquad a_{\{1,4\}}=(s_2s_3)^3,\qquad a_{\{2,5\}}=(s_3s_4)^3 .
\end{gathered}
\end{equation}

\begin{lemma}\label{lem:H4family}
The elements \eqref{eq:family} form a hexagonal family in $A[H_4]$.
\end{lemma}

\begin{proof}
In an irreducible Artin group of spherical type, the power of the product of the standard generators whose exponent is the Coxeter number is central \cite{BS}. So $a_{[i,j]}$ commutes with $s_i,\dots,s_j$. Hence $a_I$ and $a_J$ commute if $I\subset J$. They also commute if the union of $I$ and $J$ is not an interval, because then each generator that occurs in $a_I$ commutes with each one that occurs in $a_J$.

Let $\rho$ be the homomorphism from $A$ to $\mathrm{GL}_4(\mathbb Q(\sqrt5))$ with $\rho(s_i)=S_i$, where $S_i$ is the identity matrix with its $i$-th row replaced by the $i$-th row of
\[
 \begin{pmatrix}-4&1+\sqrt5&0&0\\1+\sqrt5&-4&2&0\\0&2&-4&2\\0&0&2&-4\end{pmatrix}.
\]
One checks that the matrices $S_i$ satisfy the relations of $A$. For each of the nine elements $a_I$ let $X_I=\rho(a_I)$. Another direct calculation shows that
\begin{equation}\label{eq:quadratic}
 (X_I-1)X_I=c_I(X_I-1),
\end{equation}
where $c_I=4^2$ for the four squares, $c_{[1,2]}=4^5$, $c_{[2,3]}=c_{[3,4]}=4^3$, $c_{[1,3]}=4^{10}$ and $c_{[2,4]}=4^4$. It follows that $X_I^n-1=(1+c_I+\dots+c_I^{n-1})(X_I-1)$ for $n\ge1$. So $X_I^n$ and $X_J^n$ commute if and only if $X_I$ and $X_J$ commute. For each of the $15$ pairs of crossing diagonals the matrices $X_I$ and $X_J$ do not commute. All these calculations with matrices over $\Z[\sqrt5]$ are repeated by the program of Section~\ref{sec:program}.
\end{proof}

\begin{proposition}\label{prop:H4}
$A[H_4]$ is not colorable.
\end{proposition}

\begin{proof}
Suppose that $k$ is a coloring. For $g\in A$ and $0\le i\le 5$ put $k_i(g)=k(ga_{D_i}g^{-1})$. The conjugate of a hexagonal family by $g$ is a hexagonal family, so Lemma~\ref{lem:matching} applies to the numbers $k_i(g)$ for every $g$. If a generator $s$ commutes with $a_{D_i}$, then $k_i(gs)=k_i(g)$.

We claim that $k_1(gs)=k_1(g)$ for all $g\in A$ and $s\in\{s_1,s_2,s_3\}$. For $s=s_2$ this is clear. The generator $s_1$ commutes with $a_{D_0}=s_1^2$, $a_{D_2}=s_3^2$ and $a_{D_3}=s_4^2$, and by Lemma~\ref{lem:matching} the numbers $k_0,k_2,k_3$ determine $k_1$. The generator $s_3$ commutes with $a_{D_0}=s_1^2$, $a_{D_2}=s_3^2$ and $a_{D_5}$, and the numbers $k_0,k_2,k_5$ determine $k_1$. This proves the claim.

So $k(gs_2^2g^{-1})=k(s_2^2)$ for all $g\in\spn{s_1,s_2,s_3}$. Since $m_{12}=5$ and $m_{23}=3$ are odd, $s_1$ and $s_3$ are conjugate to $s_2$ in this subgroup. Hence $k(s_1^2)=k(s_2^2)=k(s_3^2)$. But $D_0$ and $D_2$ do not cross, so $k(s_1^2)\ne k(s_3^2)$, a contradiction.
\end{proof}

By Lemma~\ref{lem:transfer} and Proposition~\ref{prop:H4}, Theorem~\ref{thm:main} follows from the next result, whose proof takes up the rest of the paper.

\begin{theorem}\label{thm:F4}
$A[F_4]$ is colorable.
\end{theorem}

\section{The dual Garside structure}\label{sec:dual}

From now on $G=A[F_4]$. Let $W$ be the Coxeter group of type $F_4$, let $T$ be its set of $24$ reflections, and let $\ell$ be the word length on $W$ with respect to $T$. We use the Coxeter element $\gamma=s_1s_3s_2s_4$ of $W$, for which $\ell(\gamma)=4$. For $u,w\in W$ write $u\le w$ if $\ell(u)+\ell(u^{-1}w)=\ell(w)$. The set $P=\{w\in W:w\le\gamma\}$ of noncrossing partitions has $105$ elements.

By theorems of Bessis \cite[Theorems~2.2.5 and~2.3.2]{Bes} there is an injective map from $P$ to $G$, which we write as an inclusion, with the following properties. It sends the generators $s_i$ of $W$ to the generators $s_i$ of $G$, and it is a section of the projection $G\to W$ over $P$. If $u,w\in P$ and $u\le w$, then $w=u\cdot(u^{-1}w)$ holds in $G$ as well. The submonoid $M$ of $G$ generated by $P$ is a Garside monoid, $G$ is its group of fractions, and the image $\delta$ of $\gamma$ is a Garside element whose set of divisors in $M$ is $P$. The elements of $T\subset P$ are conjugate in $G$ to the generators $s_i$. We call them \emph{atoms}. From the general theory of Garside groups \cite{DP,Garside} we get the following facts.

\begin{itemize}
\item[(G1)] For $x,y\in G$ put $x\le y$ if $x^{-1}y\in M$. This is a partial order that is invariant under left multiplication, and any two elements have a join and a meet. On $P=\{x:1\le x\le\delta\}$ it agrees with the order defined above.
\item[(G2)] Conjugation by $\delta$ preserves $M$. So $v\mapsto v\delta$ is an automorphism of the ordered set $G$. We have $v\le v\delta$, and for all $u,v\in G$ there is an integer $n$ with $u\le v\delta^n$.
\item[(G3)] The homomorphism $\het\colon G\to\Z$ with $\het(s_i)=1$ for all $i$ takes the value $\ell(w)$ at $w\in P$. If $x<y$, then $\het(x)<\het(y)$, and there is an atom $s$ with $x<xs\le y$. We call $\het(x)$ the \emph{height} of $x$. The height of $\delta$ is $4$.
\item[(G4)] For $x\le y$ the interval $\{v:x\le v\le y\}$ is finite.
\item[(G5)] $\delta^6$ is central, since $\gamma^6=-1$ is central in $W$, and so conjugation by $\delta^6$ fixes all atoms.
\end{itemize}

We shall often use (G3) in the following form: if $x\le y$ and $\het(x)\ge\het(y)$, then $x=y$.

Let $\Aut$ be the group of all maps $G\to G$ of the form $v\mapsto gv\delta^n$ with $g\in G$ and $n\in\Z$. They are automorphisms of the lattice $G$ and commute with $D\colon v\mapsto v\delta$. Each $\varphi\in\Aut$ changes all heights by the same amount, which we call $\het(\varphi)$. By (G5), $\varphi^6$ is a left multiplication for every $\varphi\in\Aut$. So if $\varphi$ has a fixed point, then $\varphi^6=1$. In particular, torsion-free subgroups of $\Aut$ act freely on $G$. We call $\varphi\in\Aut$ \emph{positive} if there is some $v\in G$ with $v\le\varphi(v)$. This does not change if $\varphi$ is replaced by a conjugate.

\section{Free abelian groups of rank four}\label{sec:cone}

In this section $L\le\Aut$ is a free abelian subgroup of rank $4$ that contains $D$. We write $L$ additively, denote the action by $x\cdot v$, and write $d$ for the element $D$ of $L$. So $d\cdot v=v\delta$.

\begin{lemma}\label{lem:common}
Let $x_1,\dots,x_n\in L$ be positive. Then there is $v\in G$ with $v\le x_i\cdot v$ for all $i$.
\end{lemma}

\begin{proof}
By induction there is $v'$ with $v'\le x_i\cdot v'$ for $i<n$. Choose $u$ with $u\le x_n\cdot u$. The set of all $w\ge u$ with $w\le x_i\cdot w$ for $i<n$ is not empty, since it contains $v'\delta^m$ for large $m$. Let $w$ be an element of this set of minimal height. Since $u\le x_n\cdot u\le x_n\cdot w$, the element $w\wedge(x_n\cdot w)$ belongs to the same set. By minimality it equals $w$. So $w\le x_n\cdot w$.
\end{proof}

\begin{lemma}\label{lem:positive}
Let $x,y\in L$.
\begin{itemize}
\item[(a)] If $x$ and $y$ are positive, then so is $x+y$. If $nx$ is positive for some $n\ge1$, then so is $x$.
\item[(b)] $-d$ is not positive. For each $x$ the element $x+nd$ is positive if $n$ is large, and not positive if $-n$ is large.
\item[(c)] If $5x+d$ is positive, then so is $x$.
\end{itemize}
\end{lemma}

\begin{proof}
(a) The first part follows from Lemma~\ref{lem:common}. If $v\le nx\cdot v$, put $w=v\wedge(x\cdot v)\wedge\dots\wedge((n-1)x\cdot v)$. Then $w\le x\cdot w$. (b) follows from (G2) and (G3). (c) For $0\le i\le5$ the element $ix+d$ is positive, because $5(ix+d)=i(5x+d)+(5-i)d$. By Lemma~\ref{lem:common} there is $v$ with $v\delta^{-1}\le ix\cdot v$ for $0\le i\le5$. Put $w_i=v\wedge(x\cdot v)\wedge\dots\wedge(ix\cdot v)$. Then $v=w_0\ge w_1\ge\dots\ge w_5\ge v\delta^{-1}$, and the heights of $v$ and $v\delta^{-1}$ differ by $4$. So $w_i=w_{i+1}$ for some $i\le4$. Hence $w_i\le(i+1)x\cdot v$, and it follows that $w_i\le x\cdot w_i$.
\end{proof}

For $x\in L$ let $\theta(x)$ be the supremum of the rational numbers $m/n$ with $n\ge1$ such that $nx-md$ is positive. Such numbers exist by Lemma~\ref{lem:positive}(b). The supremum is finite: if $nx-md$ is positive, then $n\het(x)\ge4m$ by (G3).

\begin{lemma}\label{lem:theta}
For $q\ge1$ and $p\in\Z$ the element $qx-pd$ is positive if and only if $p\le q\theta(x)$. The number $12\,\theta(x)$ is an integer, and $\theta(x)$ has a denominator at most $4$. In particular, $x$ is positive if and only if $\theta(x)\ge0$.
\end{lemma}

\begin{proof}
Suppose that $nx-md$ is positive and $\frac pq\le\frac mn+\frac1{5q}$. We claim that $y=qx-pd$ is positive. Indeed,
\[
 n(5y+d)=5q(nx-md)+(5qm-5np+n)d ,
\]
and $5qm-5np+n\ge0$. So $n(5y+d)$ is positive, hence $5y+d$ is, and hence $y$ is, by Lemma~\ref{lem:positive}. It follows that $qx-pd$ is positive whenever $p<q\theta(x)+\frac15$. Conversely, if $qx-pd$ is positive, then $p\le q\theta(x)$ by definition. This proves the first statement, and it shows that for every $q\ge1$ there is no integer $p$ with $q\theta(x)<p<q\theta(x)+\frac15$. If $\theta(x)$ were irrational, then some $q\theta(x)$ would have a fractional part greater than $\frac45$. So $\theta(x)=r/s$ in lowest terms. By the first statement, $sx-rd$ is positive, so the claim, with $m/n=r/s$, now shows that there is also no integer $p$ with $p=q\theta(x)+\frac15$. If $s>1$, choose $q\ge1$ with $qr\equiv-1$ modulo $s$. Then $q\theta(x)+\frac1s$ is an integer. Hence $\frac1s>\frac15$, that is, $s\le4$.
\end{proof}

We list some consequences. For $x,y\in L$, $n\ge0$ and $m\in\Z$ we have
\begin{equation}\label{eq:theta}
 \theta(x+y)\ge\theta(x)+\theta(y),\qquad\theta(nx)=n\theta(x),\qquad\theta(x+md)=\theta(x)+m,\qquad \theta(0)=0 .
\end{equation}
The first one holds since $12x-12\theta(x)d$ and $12y-12\theta(y)d$ are positive, and so is their sum.

A \emph{face} is a subset of $L$ that contains $0$, is closed under addition, and on which $\theta$ is $0$. Every face is contained in a maximal face, by Zorn's lemma.

\begin{lemma}\label{lem:face}
Let $F$ be a maximal face and let $x\in L$ be positive with $\theta(x+y)=0$ for all $y\in F$. Then $x\in F$.
\end{lemma}

\begin{proof}
Let $F'=\{nx+y:n\ge0,\ y\in F\}$. This set is closed under addition and contains $F$ and $x$. We have $\theta(nx+y)\ge0$ by \eqref{eq:theta}. For $n\ge1$ we also have $n(x+y)=(nx+y)+(n-1)y$. So $0=n\theta(x+y)\ge\theta(nx+y)$. Hence $F'$ is a face, and $F'=F$.
\end{proof}

For a maximal face $F$ and $x\in L$ put
\[
 f_F(x)=12\max_{y\in F}\theta(x+y) .
\]
The maximum exists and $f_F(x)$ is an integer, because the numbers $\theta(x+y)$ lie in $\frac1{12}\Z$ and $\theta(x+y)\le\theta(y)-\theta(-x)=-\theta(-x)$ by \eqref{eq:theta}.

\begin{lemma}\label{lem:fF}
The map $f_F\colon L\to\Z$ is a homomorphism with $f_F(d)=12$. An element $x\in L$ is positive if and only if $f_F(x)\ge0$ for all maximal faces $F$.
\end{lemma}

\begin{proof}
Clearly $f_F(x+x')\ge f_F(x)+f_F(x')$, $f_F(0)=0$ and $f_F(d)=12$. To see that $f_F$ is additive it suffices to show that $f_F(-x)\ge-f_F(x)$ for all $x$, since then $f_F(x)\ge f_F(x+x')+f_F(-x')\ge f_F(x+x')-f_F(x')$. Let $m=f_F(x)=12\theta(x+y_0)$ with $y_0\in F$, and put $z=12(x+y_0)-md$. Then $\theta(z)=0$, so $z$ is positive. For $y\in F$ we have $12(x+y_0+y)=(12x+12y_0+y)+11y$, so
\[
 m\ge12\,\theta(x+y_0+y)\ge\theta(12x+12y_0+y)=\theta(z+y)+m .
\]
Hence $\theta(z+y)\le0$, and since $z+y$ is positive we get $\theta(z+y)=0$. By Lemma~\ref{lem:face}, $z\in F$. Now $12(-x+z)=(-12x+z)+11z$ and $-12x+z=12y_0-md$. So $12\,\theta(-x+z)\ge\theta(12y_0-md)=-m$, and $f_F(-x)\ge-m$.

If $x$ is positive, then $f_F(x)\ge12\,\theta(x)\ge0$. Conversely, let $f_F(x)\ge0$ for all $F$. Put $z=12x-12\theta(x)d$. Then $\theta(nz)=0$ for all $n\ge0$, so $z$ lies in some maximal face $F$, and $\theta(z+y)=0$ for all $y\in F$. Hence $0=f_F(z)=12f_F(x)-144\,\theta(x)$, so $\theta(x)=f_F(x)/12\ge0$ and $x$ is positive.
\end{proof}

\begin{proposition}\label{prop:cone}
There are exactly four maximal faces $F_1,\dots,F_4$. The homomorphism $f=(f_{F_1},\dots,f_{F_4})\colon L\to\Z^4$ is injective, its image has finite index, $f(d)=12\cdot\one$, and $x\in L$ is positive if and only if $f(x)\ge0$.
\end{proposition}

\begin{proof}
Let $F_1,\dots,F_k$ be distinct maximal faces. For $i\ne j$ there are $x_{ij}\in F_i$ and $x_{ji}\in F_j$ such that $x_{ij}+x_{ji}-d$ is positive. To see this, choose $y\in F_j\setminus F_i$. By Lemma~\ref{lem:face} there is $x\in F_i$ with $\theta(x+y)>0$. Then $\theta(x+y)\ge\frac14$ by Lemma~\ref{lem:theta}, and we can take $4x$ and $4y$. We choose such elements for each pair and put $v_i=\sum_{j\ne i}x_{ij}\in F_i$. Then $v_i$ is positive, $v_i+v_j-d$ is positive for $i\ne j$, and $2v_i-d$ is not positive. By Lemma~\ref{lem:common} there is $v\in G$ with $v\le v_i\cdot v$ for all $i$ and $v\le(v_i+v_j-d)\cdot v$ for all $i\ne j$. Put $u_i=(-v_i)\cdot v$ and $w_i=(v_i-d)\cdot v$. Then $u_i\le v$, $w_i\ge v\delta^{-1}$, $u_i\le w_j$ for $i\ne j$, and $u_i\not\le w_i$. So in the sequence
\[
 v\ \ge\ v\wedge w_1\ \ge\ v\wedge w_1\wedge w_2\ \ge\ \dots\ \ge\ v\wedge w_1\wedge\dots\wedge w_k\ \ge\ v\delta^{-1}
\]
the first $k$ inequalities are strict, because $u_i$ is less than or equal to the $i$-th term but not to the next one. Comparing heights we get $k\le4$.

Hence there are at most four maximal faces. Let $f$ be the homomorphism with all $f_F$ as components. If $f(x)=0$, then $x$ and $-x$ are positive. By Lemma~\ref{lem:common} there is $v$ with $v\le x\cdot v$ and $v\le(-x)\cdot v$. So $x\cdot v=v$, and $x=0$ because $L$ acts freely. Hence $f$ is injective. Since $L$ has rank $4$, the number of maximal faces is $4$, and $f(L)$ has finite index in $\Z^4$. The remaining statements are contained in Lemma~\ref{lem:fF}.
\end{proof}

\section{Grids}\label{sec:grid}

Let $a,b,c\in G$ commute with each other and suppose that
\begin{equation}\label{eq:independent}
 \text{if }x,y,z\in\Z\text{ and }a^xb^yc^z\text{ is central in }G,\text{ then }x=y=z=0 .
\end{equation}
Let $L$ be the subgroup of $\Aut$ generated by $D$ and the left multiplications by $a,b,c$. It is free abelian of rank $4$. Indeed, if $a^xb^yc^zv\delta^n=v$ for all $v$, then the sixth power of this map is $1$, so $a^{6x}b^{6y}c^{6z}=\delta^{-6n}$ is central. Hence $x=y=z=0$ and then $n=0$. We call $L$ the \emph{flat} of $a,b,c$. Let $f$ be as in Proposition~\ref{prop:cone}. Choose $N\ge1$ such that $12N\Z^4\subset f(6L)$, and for $p\in\Z^4$ let $M_p\in L$ be the element with $f(M_p)=12Np$. Then
\begin{itemize}
\item[(M1)] $M_{p+q}=M_pM_q$, and $M_\one=D^N$,
\item[(M2)] $M_p$ is the left multiplication by an element $m_p$ of $G$,
\item[(M3)] for $p\in\Z^4$ and $n\in\Z$ the map $M_pD^n$ is positive if and only if $Np+n\one\ge0$.
\end{itemize}
If $N$ has these properties, then so does each multiple $KN$ with $K\ge1$, with the maps $M_{Kp}$ in place of $M_p$. We shall replace $N$ by a multiple several times. We define operators $T_i$ and $T_i'$ on $G$ by
\[
 T_iv=v\vee M_{e_i}(v)\delta^{1-N},\qquad T_i'v=v\wedge M_{-e_i}(v)\delta^{N-1}\qquad(1\le i\le4).
\]
They preserve the order and commute with every element of $\Aut$ that commutes with $M_{e_i}$. We call $v\in G$ \emph{$i$-ready} if $v\le M_{e_i}(v)\le v\delta^N$.

\begin{lemma}\label{lem:T}
\begin{itemize}
\item[(a)] For $v,w\in G$ we have $T_iv\le w$ if and only if $v\le T'_iw$. Moreover, $T'_iv<v<T_iv$.
\item[(b)] $\het(M_{e_i})=N$.
\item[(c)] If $v$ is $i$-ready, then so are $T_iv$ and $T_i'v$. In this case $T_i'T_iv=T_iT_i'v=v$, $\het(T_iv)=\het(v)+1$, $T_i^Nv=M_{e_i}(v)$, $T_iv\le v\delta$ and $T_i^2v\not\le v\delta$.
\item[(d)] If $v$ is $i$-ready and $N$ is replaced by a multiple $KN$, then $v$ remains $i$-ready and $T_iv$ does not change.
\end{itemize}
\end{lemma}

\begin{proof}
(a) Both conditions say that $v\le w$ and $M_{e_i}(v)\delta^{1-N}\le w$. If $T_iv=v$, then $M_{e_i}(v)\le v\delta^{N-1}$, so $M_{-e_i}D^{N-1}$ is positive, which contradicts (M3). If $T_i'v=v$, then $v\le M_{-e_i}(v)\delta^{N-1}$, and we get the same contradiction.

(b), (c) Let $v$ be $i$-ready. The operator $T_i$ preserves joins. So $T_i^nv$ is the join of the elements $M_{e_i}^j(v)\delta^{j(1-N)}$ with $0\le j\le n$. For $1\le j\le n\le N$ such an element is
\[
 (M_{e_i}D^{-N})^{j-1}M_{e_i}(v)\,\delta^{j-N}\le M_{e_i}(v)\delta^{j-N}\le M_{e_i}(v),
\]
since $M_{e_i}(v)\delta^{-N}\le v$. So $T_i^Nv\le M_{e_i}(v)$. By (a), $\het(T_i^Nv)\ge\het(v)+N$, and hence $\het(M_{e_i})\ge N$. By Lemma~\ref{lem:common} there is $v$ with $v\le M_{e_i}(v)$ for all $i$. For each $i$ we then have $v\le M_{\one-e_i}(v)$ and hence $M_{e_i}(v)\le M_\one(v)=v\delta^N$. So $v$ is $i$-ready for all $i$. The four heights $\het(M_{e_i})\ge N$ add up to $\het(D^N)=4N$, which proves (b). Now $T_i^Nv\le M_{e_i}(v)$, and the height of $T_i^Nv$ is at least that of $M_{e_i}(v)$. So these elements are equal, and each application of $T_i$ raises the height by exactly $1$. Dually, $T_i'^{\,N}v=M_{-e_i}(v)$, and $T_i'$ lowers the height by exactly $1$. Since $T_i$ and $T_i'$ commute with $M_{e_i}$ and $D$, they preserve the set of $i$-ready elements. By (a) we have $v\le T_i'T_iv$ and $T_iT_i'v\le v$, and comparing heights we get equalities. Next, $M_{e_i}(v)\delta^{1-N}\le v\delta$ gives $T_iv\le v\delta$. If $T_i^2v\le v\delta$, then
\[
 M_{2e_i}(v)=T_i^{2N-2}T_i^2v\le T_i^{2N-2}(v)\,\delta\le v\delta^{2N-1},
\]
so $M_{-2e_i}D^{2N-1}$ is positive, which contradicts (M3).

(d) We have $v\le M_{e_i}^K(v)\le v\delta^{KN}$. Since $M_{e_i}^{K-1}(v)\delta^{-(K-1)N}\le v$, we also have $M_{e_i}^K(v)\delta^{1-KN}\le M_{e_i}(v)\delta^{1-N}$. So the new value of $T_iv$ is at most the old one. By (c) both have height $\het(v)+1$.
\end{proof}

The next lemma will be used for two different sets $\cS$.

\begin{lemma}\label{lem:removal}
Let $\cS\subset G$ be closed under joins and meets and let $i$ be such that all elements of $\cS$ are $i$-ready and $T_i$ maps $\cS$ bijectively to itself. Let $R$ be an automorphism of the lattice $\cS$ that commutes with $T_i$ and satisfies $Ru\ge u$ for all $u\in\cS$. If $v,w\in\cS$, $v\le w$ and $T_iv\not\le w$, then $T_iRv\not\le Rv\vee w$.
\end{lemma}

\begin{proof}
If $RT_iv=T_iRv\le Rv\vee w$, then $T_iv\le v\vee R^{-1}w\le w$.
\end{proof}

Let $\cF$ be the set of all $v\in G$ with $v\le M_{e_i}(v)$ for $1\le i\le4$. We have seen that $\cF$ is not empty and that its elements are $i$-ready for all $i$. It is closed under joins, meets, the operators $T_i$ and $T'_i$, and all elements of $\Aut$ that commute with the maps $M_p$. For $i\ne j$ and every $v\in G$, both $T_iT_jv$ and $T_jT_iv$ are equal to the join of the elements $M_{e_S}(v)\delta^{|S|(1-N)}$ over all $S\subset\{i,j\}$, where $e_S=\sum_{s\in S}e_s$. So the operators $T_i$ commute with each other. On $\cF$ we can define $T^p=T_1^{p_1}T_2^{p_2}T_3^{p_3}T_4^{p_4}$ for all $p\in\Z^4$. Then $\het(T^pv)=\het(v)+p_1+p_2+p_3+p_4$ and $T^{Np}v=M_p(v)$. We claim that $T^\one v=v\delta$ for $v\in\cF$. Indeed, $T^\one v$ is the join of the elements $M_{e_S}(v)\delta^{|S|(1-N)}$ for $S\subset\{1,2,3,4\}$. If $S$ is not empty, then $M_{e_S}(v)\le v\delta^N$, and so this element is at most $v\delta^{|S|-(|S|-1)N}\le v\delta$. So $T^\one v\le v\delta$, and both sides have the same height.

\begin{proposition}\label{prop:grid}
Let $v_0\in\cF$ and put $F(p)=T^pv_0$ for $p\in\Z^4$. Then $F$ is an isomorphism of lattices from $\Z^4$ to $\cF$. In particular, $F(p)\le F(q)$ if and only if $p\le q$.
\end{proposition}

\begin{proof}
If $p\le q$, then $F(p)\le F(q)$. Conversely, let $E=\{z\in\Z^4:v_0\le F(z)\}$. The operators $T^p$ preserve the order on $\cF$. So $E$ is closed under addition, and $F(p)\le F(q)$ if and only if $q-p\in E$. Suppose that $z\in E$ has a coordinate $z_i<0$. Adding an element of $\Z_{\ge0}^4\subset E$ we may assume that $z=-e_i+K(\one-e_i)$ with $K\ge0$. Then $Nz\in E$, so $v_0\le M_z(v_0)$. But $M_z$ is not positive by (M3), a contradiction.

To see that $F$ preserves joins, we show that $w=F(p)\vee F(q)$ is equal to $F(p\vee q)$. Applying $T^{-(p\wedge q)}$ we may assume that $p\wedge q=0$. If $p=0$ this is clear. Otherwise write $p=p'+e_i$ with $p'\ge0$. Then $q_i=0$. By induction on the sum of the coordinates of $p$ we have $F(p'+q)=F(p')\vee F(q)\le w\le F(p+q)$. Moreover $w\ne F(p'+q)$, because $F(p)\not\le F(p'+q)$. Since the heights of $F(p'+q)$ and $F(p+q)$ differ by $1$, we get $w=F(p+q)$. The proof for meets is the same with the order reversed.

It remains to show that $F$ is surjective. Let $w\in\cF$. The set of all $p$ with $F(p)\le w$ is not empty and is bounded above, by (G2) and the equation $F(p+n\one)=F(p)\delta^n$. It is closed under joins, so it has a largest element $q$. Put $v=F(q)$. Then $v\le w$ and $T_iv\not\le w$ for all $i$. Suppose that $v\ne w$. By (G3) there is an atom $s$ with $vs\le w$. Put $w'=w\wedge v\delta\in\cF$. Then $vs\le w'$, and $T_iv\not\le w'$ for all $i$. By Lemma~\ref{lem:removal}, applied to $\cS=\cF$ and $R=T^{e_1+\dots+e_{i-1}}$, the elements
\[
 w'\vee T^{e_1+\dots+e_i}v\qquad(i=0,1,2,3,4)
\]
form a strictly increasing sequence from $w'$ to $v\delta$. So $\het(v\delta)\ge\het(w')+4>\het(v)+4$, a contradiction.
\end{proof}

We call $\cF$ the \emph{grid} of the flat $L$, and we fix the parametrization $F$. If $N$ is replaced by a multiple, then $\cF$ and $F$ do not change. Indeed, the new set contains the old one, and by Lemma~\ref{lem:T}(d) and Proposition~\ref{prop:grid} both are the orbit of the same element $v_0$ under the same operators $T^p$.

\begin{corollary}\label{cor:translate}
Suppose that $\varphi\in\Aut$ commutes with $M_{Kp}$ for some $K\ge1$ and all $p\in\Z^4$. Then there is $x\in\Z^4$ with $\varphi(F(p))=F(p+x)$ for all $p\in\Z^4$.
\end{corollary}

\begin{proof}
We may replace $N$ by $KN$. Then $\varphi$ maps $\cF$ to itself and commutes with the operators $T_i$. If $\varphi(v_0)=F(x)$, then $\varphi(F(p))=T^p\varphi(v_0)=F(p+x)$.
\end{proof}

We say that $\varphi$ \emph{translates the grid by $x$}. Its height is then the sum $x_1+x_2+x_3+x_4$. The map $D$ translates the grid by $\one$. We denote by $x,y,z\in\Z^4$ the vectors by which the left multiplications by $a,b,c$ translate the grid. The vectors $x,y,z,\one$ are linearly independent, because $L$ acts freely. So
\begin{equation}\label{eq:separate}
 \text{for }i\ne j\text{ the equations }x_i=x_j,\ y_i=y_j,\ z_i=z_j\text{ do not all hold.}
\end{equation}

\begin{lemma}\label{lem:intrinsic}
Let $\varphi\in L$ translate the grid by $u\in\Z^4$. Then $\varphi$ is positive if and only if $u\ge0$.
\end{lemma}

\begin{proof}
If $u\ge0$, then $F(0)\le\varphi(F(0))$. Conversely, let $\varphi$ be positive. Then so is $\varphi^N$, which agrees with $M_u$ on the grid. Since $L$ acts freely, $\varphi^N=M_u$, and $u\ge0$ by (M3).
\end{proof}

So $aD^n$ is positive if and only if $x_i+n\ge0$ for all $i$. For $a\in G$ let $-\low(a)$ be the least integer $n$ such that $v\le av\delta^n$ for some $v\in G$, if it exists, and let $\high(a)=-\low(a^{-1})$. Then
\begin{equation}\label{eq:lowhigh}
 \low(a)=\min_ix_i,\qquad\high(a)=\max_ix_i,\qquad\het(a)=x_1+x_2+x_3+x_4 .
\end{equation}
The left-hand sides depend only on $a$ and not on $b$, $c$ or the parametrization of the grid.

\section{Branching}\label{sec:walls}

We keep the notation of Section~\ref{sec:grid}. In this section we use only the elements $a$ and $b$ of the flat. The equivalence relation on $\{1,2,3,4\}$ for which $i$ and $j$ are equivalent if $x_i=x_j$ and $y_i=y_j$ divides the four indices into \emph{classes of $(a,b)$}. For $S\subset\{1,2,3,4\}$ we write $e_S=\sum_{s\in S}e_s$.

\begin{lemma}\label{lem:class}
Let $S$ be a class of $(a,b)$ and suppose that $g\in G$ commutes with $a$ and $b$. Then $g$ commutes with $m_{e_S}^K$ for some $K\ge1$.
\end{lemma}

\begin{proof}
Let $i\in S$. For $n\ge0$ define $\Phi_n\colon G\to G$ by
\[
 \Phi_n(v)=v\vee\bigl(a^nv\delta^{n(1-x_i)}\wedge a^{-n}v\delta^{n(1+x_i)}\wedge b^nv\delta^{n(1-y_i)}\wedge b^{-n}v\delta^{n(1+y_i)}\bigr).
\]
By Proposition~\ref{prop:grid}, $\Phi_n(F(p))=F(p+u)$, where $u_j=\max\bigl(0,\;n-n\max(|x_j-x_i|,|y_j-y_i|)\bigr)$. So $u=n e_S$. The map $\Phi_n$ preserves the order and commutes with $D$ and with the left multiplication by $g$. Let $v=F(0)$ and choose $r\ge0$ with $v\delta^{-r}\le gv\le v\delta^r$. For $k\ge0$ let $h_k=m_{e_S}^k$. Then $h_kv=F(kNe_S)=\Phi_{kN}(v)$, so $gh_kv=\Phi_{kN}(gv)$ lies between $h_kv\delta^{-r}$ and $h_kv\delta^r$. Hence $h_k^{-1}gh_kv$ lies between $v\delta^{-r}$ and $v\delta^r$ for all $k\ge0$. By (G4) there are $k<k'$ with $h_k^{-1}gh_k=h_{k'}^{-1}gh_{k'}$. So $g$ commutes with $h_{k'-k}$.
\end{proof}

\begin{lemma}\label{lem:fold}
Suppose that $g,h\in G$ both commute with $a$ and $b$, and that $g$ and $h$ are apart. Then some class of $(a,b)$ has at least two elements.
\end{lemma}

\begin{proof}
Otherwise, by Lemma~\ref{lem:class}, there is $K\ge1$ such that $g$ and $h$ commute with $m_{e_i}^K$ for all $i$. By Corollary~\ref{cor:translate} both translate the grid. So $ghF(0)=hgF(0)$ and $gh=hg$, a contradiction.
\end{proof}

Now let $\{1,2,3,4\}=\{i,j,k,l\}$ and suppose that the classes of $(a,b)$ are $\{i\}$, $\{j\}$ and $\{k,l\}$. Let $\cY$ be the set of all $v\in G$ with
\[
 v\le M_{e_i}(v),\qquad v\le M_{e_j}(v),\qquad v\le M_{e_k+e_l}(v).
\]
Then $\cF\subset\cY$. The elements of $\cY$ are $i$-ready and $j$-ready, because $M_{e_i}(v)\le M_{e_i}M_{e_j}M_{e_k+e_l}(v)=v\delta^N$ and similarly for $j$. The set $\cY$ is closed under joins and meets, under $T_i,T_i',T_j,T_j',D,D^{-1}$, and under all elements of $\Aut$ that commute with $M_{e_i},M_{e_j}$ and $M_{e_k+e_l}$. On $\cY$ we define $R=T_i^{-1}T_j^{-1}D$. This is an automorphism of the lattice $\cY$ that raises heights by $2$. As in the computation of $T^\one$ above, $T_iT_jv$ is the join of $v$, $M_{e_i}(v)\delta^{1-N}$, $M_{e_j}(v)\delta^{1-N}$ and $M_{e_i+e_j}(v)\delta^{2-2N}$, all of which are at most $v\delta$. So $Rv\ge v$. On the grid we have $R\,F(p)=F(p+e_k+e_l)$.

\begin{definition}
A \emph{branch of type $(i,j)$ at $p\in\Z^4$} is a pair $(w,z)$ of elements of $\cY$ with $w\notin\cF$ such that
\[
 F(p)<w<R\,F(p),\qquad w<z<Rw,\qquad z\ne R\,F(p).
\]
\end{definition}

If $(w,z)$ is a branch at $p$, then $w$ and $z$ have heights $\het(F(p))+1$ and $\het(F(p))+2$. If $N$ is replaced by a multiple, then the set $\cY$ can only become larger, and by Lemma~\ref{lem:T}(d) the maps $T_i$, $T_j$ and $R$ do not change on the old set. So branches remain branches.

\begin{lemma}\label{lem:branch}
Suppose that the classes of $(a,b)$ are $\{i\}$, $\{j\}$, $\{k,l\}$, and that there are $g,h\in G$ that commute with $a$ and $b$ and are apart. Then, after $N$ has been replaced by a suitable multiple, there is $p\in\Z^4$ such that there is a branch of type $(i,j)$ at every point of $p+\Z e_i+\Z e_j+\Z\one$.
\end{lemma}

\begin{proof}
\emph{Step 1.} There is an element $g'$ of $G$ that commutes with $a$ and $b$ such that $g'F(0)\notin\cF$. We show that we can take a positive power of $g$ or $h$. Suppose that $g^nF(0)=F(p_n)$ with $p_n\in\Z^4$ for all $n\ge0$. Choose $n<n'$ with $p_{n'}-p_n=Nr$ for some $r\in\Z^4$. Then $g^{n'}F(0)=m_rg^nF(0)$. So $g^{n'-n}=m_r$. If the same is true for $h$, then some positive power of $h$ is equal to $m_{r'}$ for some $r'\in\Z^4$. But $m_r$ and $m_{r'}$ commute, which contradicts the assumption that $g$ and $h$ are apart.

By Lemma~\ref{lem:class} we may assume, after replacing $N$ by a multiple, that $g'$ commutes with $m_{e_i}$, $m_{e_j}$ and $m_{e_k+e_l}$. Then $w_0=g'F(0)$ belongs to $\cY$.

\emph{Step 2.} Let $u\in\cY$ with $u<w_0$, $T_iu\not\le w_0$ and $T_ju\not\le w_0$. We claim that $w=w_0\wedge u\delta$ satisfies $u<w\le Ru$. The first inequality holds because $us\le w_0$ for some atom $s$. Moreover $w\in\cY$, $T_iu\not\le w$ and $T_ju\not\le w$. We apply Lemma~\ref{lem:removal} to $\cS=\cY$ twice. First, $T_iT_jRu\not\le T_jRu\vee w$. Since $T_iT_jRu=u\delta$, the element $T_jRu\vee w$ lies between $T_jRu$ and $u\delta$, whose heights differ by $1$, and is not equal to $u\delta$. So it is equal to $T_jRu$, that is, $w\le T_jRu$. Second, $T_jRu\not\le Ru\vee w$. So $Ru\vee w$ lies between $Ru$ and $T_jRu$ and is not equal to $T_jRu$. Hence $w\le Ru$.

\emph{Step 3.} As in the proof of Proposition~\ref{prop:grid} there is a largest $p\in\Z^4$ with $F(p)\le w_0$. Put $u=F(p)$. Then $u\ne w_0$, and none of the elements $T_iu$, $T_ju$, $F(p+e_k)$, $F(p+e_l)$ is less than or equal to $w_0$. By Step~2, $w=w_0\wedge u\delta$ satisfies $u<w\le Ru$. We have $Ru=F(p+e_k+e_l)\not\le w_0$, so $w\ne Ru$. If $w$ were in $\cF$, then $w=F(p')\le w_0$ with $p'>p$, which contradicts the choice of $p$.

\emph{Step 4.} We look for $z\in\cY$ with $w<z<Rw$ and $z\ne Ru$. If $w=w_0$, then the two elements $g'F(e_k)$ and $g'F(e_l)$ belong to $\cY$ and lie strictly between $g'F(0)=w$ and $g'F(e_k+e_l)=Rw$. At least one of them is different from $Ru$. If $w<w_0$, then $T_iw\not\le w_0$ and $T_jw\not\le w_0$, because $T_iu\le T_iw$ and $T_ju\le T_jw$. By Step~2, applied to $w$, the element $z=w_0\wedge w\delta$ satisfies $w<z\le Rw$. Since $z\le w_0$, $Ru\not\le w_0$ and $Ru\le Rw$, we have $z\ne Ru$ and $z\ne Rw$.

So $(w,z)$ is a branch at $p$. The maps $T_i$, $T_j$, $D$ and their inverses preserve $\cY$, $\cF$ and the order, and they commute with $R$. So they map branches to branches.
\end{proof}

\begin{lemma}\label{lem:escape}
If $(w,z)$ is a branch of type $(i,j)$ at $p$, then $w\le T_i^{-1}F(p)\delta$ and $z\le T_i^{-1}w\delta$, but $z\not\le T_i^{-1}F(p)\delta$.
\end{lemma}

\begin{proof}
Let $u=F(p)$. We have $T_i^{-1}D=T_jR$ on $\cY$, so $w\le Ru\le T_jRu$ and $z\le Rw\le T_jRw$. Suppose that $z\le T_jRu$. The elements $z$ and $Ru$ are distinct, have the same height, and are less than $Rw$, whose height is greater by $1$. So $Rw=z\vee Ru\le T_jRu$. Both sides have the same height, so $Rw=T_jRu$ and $w=T_ju\in\cF$, a contradiction.
\end{proof}

\section{Triangles}\label{sec:triangles}

Let $\Delta$ be a set of three elements $\{a,b,c\}$ of $G$ that commute with each other. We call $\Delta$ a \emph{triangle} if for each of its elements $g$ there is an element of $G$ that commutes with the other two elements of $\Delta$ and is apart from $g$. In particular, $a,b,c$ are distinct.

\begin{lemma}\label{lem:triangle}
A triangle $\{a,b,c\}$ satisfies \eqref{eq:independent}.
\end{lemma}

\begin{proof}
Suppose that $a^xb^yc^z$ is central, and let $a'$ commute with $b$ and $c$ and be apart from $a$. Then $a'$ commutes with $a^x$, so $x=0$. By symmetry $y=z=0$.
\end{proof}

So a triangle has a flat and a grid. As before, let $x,y,z\in\Z^4$ be the vectors by which $a,b,c$ translate the grid. We say that $x$ has \emph{direction} $i$ if its three coordinates other than $x_i$ are equal to each other and different from $x_i$. We say that $x$ is \emph{split} if it has exactly two different values, each at two coordinates.

\begin{lemma}\label{lem:types}
Let $\{a,b,c\}$ be a triangle.
\begin{itemize}
\item[(a)] Each of $x,y,z$ either has a direction or is split.
\item[(b)] If $x$ has direction $i$, then the other indices can be named $j,k,l$ in such a way that $\{i\},\{j\},\{k,l\}$ are the classes of $(a,b)$ and $\{i\},\{k\},\{j,l\}$ are the classes of $(a,c)$.
\item[(c)] If $x$ is split, then exactly one of $y$ and $z$ is constant on the set $\{i:x_i=\min_jx_j\}$.
\item[(d)] If $x$ has direction $i$ and $y$ has direction $j$, then $i\ne j$.
\end{itemize}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:fold} there are sets $P_x,P_y,P_z\subset\{1,2,3,4\}$ with two elements each such that $y$ and $z$ are constant on $P_x$, $z$ and $x$ are constant on $P_y$, and $x$ and $y$ are constant on $P_z$. By \eqref{eq:separate} no two of the three sets are equal, $x$ is not constant on $P_x$, $y$ is not constant on $P_y$, and $z$ is not constant on $P_z$.

(a) The vector $x$ is constant on the different sets $P_y$ and $P_z$, and it is not constant. If $P_y$ and $P_z$ have a common element, then $x$ has a direction. If they are disjoint, then $x$ is split. The same holds for $y$ and $z$.

(b) Neither $P_y$ nor $P_z$ contains $i$. So $P_y=\{j,l\}$ and $P_z=\{k,l\}$ for suitable names. We have $y_k=y_l$, and $y_j\ne y_l$, because $y$ is not constant on $P_y$. So the classes of $(a,b)$ are as stated. In the same way $z_j=z_l$ and $z_k\ne z_l$.

(c) If $x$ is split, then $P_y$ and $P_z$ are the two sets on which $x$ is constant. On $P_y$ the vector $z$ is constant and $y$ is not. On $P_z$ the vector $y$ is constant and $z$ is not.

(d) If $i=j$, then $y$ is constant on $P_x$, so $i\notin P_x$. But then $x$ is also constant on $P_x$, a contradiction.
\end{proof}

\begin{lemma}\label{lem:short}
Let $(a_D)$ be a hexagonal family in $G$. If $D,E,E'$ are three distinct diagonals that do not cross each other, then $\{a_D,a_E,a_{E'}\}$ is a triangle. If in addition $D$ is short, then the vector by which $a_D$ translates the grid of this triangle has a direction.
\end{lemma}

\begin{proof}
The three diagonals form a triangulation of the hexagon. If we remove one of them, then a quadrilateral appears, and the other diagonal of this quadrilateral crosses the removed diagonal but none of the remaining two. This proves the first statement.

Let $D$ be short and write $a=a_D$. Suppose that the vector $x$ of $a$ is split for some triangulation that contains $D$. If the two values of a split vector are $\mu$ and $\nu$, then their sum is half the sum of the coordinates. If $x$ has a direction and the values $\mu,\nu,\nu,\nu$ with $\mu\ne\nu$, then this is not the case, since $\mu+3\nu\ne2(\mu+\nu)$. So by \eqref{eq:lowhigh}, $x$ is split if and only if
\begin{equation}\label{eq:split}
 \het(a)=2(\low(a)+\high(a)) .
\end{equation}
This condition depends only on $a$. Hence the vector of $a$ is split for every triangulation that contains $D$.

The diagonals other than $D$ that do not cross $D$ are the diagonals of the pentagon that remains when the triangle at $D$ is removed. They can be numbered $E_1,\dots,E_5$ such that $E_s$ and $E_{s+1}$ do not cross, with indices modulo $5$. Let $b=a_{E_s}$. In the flat of a triangle that contains $a$ and $b$, let $y$ be the vector of $b$. We claim that it depends only on $a$ and $b$, and not on the third element, whether $y$ is constant on the set where $x$ is minimal. Indeed, this is the case if and only if there are integers $t$ and $m\ge0$ with
\[
 y-t\one+m(x-\low(a)\one)\ge0\qquad\text{and}\qquad-y+t\one+m(x-\low(a)\one)\ge0 .
\]
By Lemma~\ref{lem:intrinsic} these inequalities say that $v\mapsto ba^mv\delta^{-t-m\low(a)}$ and $v\mapsto b^{-1}a^mv\delta^{t-m\low(a)}$ are positive, which depends only on $a$ and $b$. By Lemma~\ref{lem:types}(c), applied to the triangle $\{a,a_{E_s},a_{E_{s+1}}\}$, the condition holds for exactly one of $a_{E_s}$ and $a_{E_{s+1}}$. This is impossible for all $s$ modulo $5$, because $5$ is odd.
\end{proof}

\section{Rows and colors}\label{sec:colors}

We say that $a\in G$ \emph{has a direction} if it belongs to a triangle in which its vector has a direction. Then \eqref{eq:split} does not hold for $a$, so in every triangle that contains $a$ its vector has a direction. Suppose that $a$ has a direction. Let $a^\circ=a$ if $\het(a)<2(\low(a)+\high(a))$, and $a^\circ=a^{-1}$ otherwise. Put
\[
 r=\high(a)-\low(a)\ge1,\qquad\rho(v)=a^\circ v\delta^{-\low(a^\circ)}\quad(v\in G).
\]
If the vector $x$ of $a$ in some triangle has direction $i$, then the difference $2(\low(a)+\high(a))-\het(a)$ is equal to $x_i-x_j$ for each $j\ne i$. It follows that
\begin{equation}\label{eq:rho}
 \rho(F(p))=F(p+re_i)\qquad(p\in\Z^4) .
\end{equation}
The map $\rho\in\Aut$ depends only on $a$. We have $\het(\rho)=r$, and by Lemma~\ref{lem:intrinsic}, for $n\ge1$ the map $\rho^{-n}D^m$ is positive if and only if $m\ge nr$.

\begin{definition}
A \emph{row} of $a$ is a map $u\colon\Z\to G$ with $u(t)\le u(t+1)\le u(t)\delta$ and $u(t+r)=\rho(u(t))$ for all $t\in\Z$.
\end{definition}

In the grid of a triangle in which $a$ has direction $i$, the maps $t\mapsto F(p+te_i)$ are rows of $a$, by \eqref{eq:rho}.

\begin{lemma}\label{lem:row}
Let $u$ be a row of $a$. Then $\het(u(t+1))=\het(u(t))+1$ and $u(t+1)\not\le u(t-1)\delta$ for all $t\in\Z$. In particular, $u(t)^{-1}u(t+1)$ is an atom.
\end{lemma}

\begin{proof}
If $u(t+1)=u(t)$, then $\rho(u(t))=u(t+r)\le u(t+1)\delta^{r-1}=u(t)\delta^{r-1}$. So $\rho^{-1}D^{r-1}$ is positive, a contradiction. So the heights increase strictly, and since $\het(u(t+r))=\het(u(t))+r$, each step is $1$. If $u(t+1)\le u(t-1)\delta$, then
\[
 \rho^2(u(t-1))=u(t-1+2r)\le u(t+1)\delta^{2r-2}\le u(t-1)\delta^{2r-1},
\]
so $\rho^{-2}D^{2r-1}$ is positive, a contradiction.
\end{proof}

We call the atoms $\alpha(t)=u(t)^{-1}u(t+1)$ the \emph{labels} of the row $u$. For $x\in P$ put
\[
 \partial x=x^{-1}\delta\in P,\qquad\tau(x)=\delta^{-1}x\delta\in P .
\]
For $x,y\in P$ we have $xy\le\delta$ if and only if $y\le\partial x$. We call a row \emph{steady} if $\alpha(t)=\alpha(t-1)$ for all $t$, and \emph{twisted} if $\alpha(t)=\tau(\alpha(t-1))$ for all $t$.

Let $T_0$ and $T_1$ be the sets of reflections in $W$ that are conjugate to $s_1$ and to $s_3$, respectively. They have $12$ elements each, $s_2\in T_0$, $s_4\in T_1$, and $T=T_0\sqcup T_1$. The \emph{class} of an atom is $0$ if it belongs to $T_0$ and $1$ if it belongs to $T_1$. Atoms that are conjugate in $G$ have the same class. We need the following facts about the finite lattice $P$. They are checked by the program of Section~\ref{sec:program}.

\begin{lemma}\label{lem:local}
\begin{itemize}
\item[(i)] $\tau(x)\ne x$ for every atom $x$.
\item[(ii)] If $x$ is an atom, $y\in P$ and $xy\le\delta$, then $x\vee y=xy$ and $\tau(x)\vee y=y\tau(x)$.
\item[(iii)] If $x$ and $y$ are atoms with $xy=yx\le\delta$, then $x$ and $y$ have different classes.
\item[(iv)] If $x$ and $y$ are as in \textup{(iii)}, then at least one of the pairs $(\tau(x),y)$ and $(x,\tau(y))$ does not have the property in \textup{(iii)}.
\end{itemize}
\end{lemma}

\begin{lemma}\label{lem:step}
Let $u$ and $v$ be rows of $a$ such that $u(t)\le v(t)\le u(t-1)\delta$ for all $t$. Put $y(t)=u(t)^{-1}v(t)$.
\begin{itemize}
\item[(a)] If $u$ is steady, then $y(t)$ does not depend on $t$, and $v$ is steady. The labels of $u$ and $v$ have the same class.
\item[(b)] If $u$ is twisted, then $v$ is twisted, and $u$ and $v$ have the same labels.
\end{itemize}
\end{lemma}

\begin{proof}
Let $\alpha(t)$ and $\beta(t)$ be the labels of $u$ and $v$. Then $\alpha(t-1)y(t)=u(t-1)^{-1}v(t)\le\delta$. By Lemma~\ref{lem:row}, $u(t+1)\not\le u(t-1)\delta$, and so $u(t+1)\not\le v(t)$. Hence $v(t)<u(t+1)\vee v(t)\le v(t+1)$, and comparing heights we get $u(t+1)\vee v(t)=v(t+1)$. So
\[
 u(t)^{-1}v(t+1)=\alpha(t)\vee y(t).
\]
If $u$ is steady with label $\alpha$, then Lemma~\ref{lem:local}(ii) with $x=\alpha$ and $y=y(t)$ gives $u(t)^{-1}v(t+1)=\alpha y(t)$. So $y(t+1)=\alpha^{-1}\alpha y(t)=y(t)$. Hence $\beta(t)=y(t)^{-1}\alpha y(t)$ does not depend on $t$ and has the same class as $\alpha$. If $u$ is twisted, then Lemma~\ref{lem:local}(ii) with $x=\alpha(t-1)$ and $\tau(x)=\alpha(t)$ gives $u(t)^{-1}v(t+1)=y(t)\alpha(t)$. So $\beta(t)=\alpha(t)$.
\end{proof}

\begin{lemma}\label{lem:allrows}
If one row of $a$ is steady, then all rows of $a$ are steady, and all their labels have the same class. If one row of $a$ is twisted, then all rows of $a$ are twisted.
\end{lemma}

\begin{proof}
We say that a row $v$ is \emph{like} a row $u$ if the following holds: if $u$ is steady with a label of class $\kappa$, then so is $v$; and if $u$ is twisted, then so is $v$. Every row $u$ has the rows $t\mapsto u(t+1)$ and $t\mapsto u(t)\delta^n$, $n\in\Z$, which are like $u$. The pointwise join and the pointwise meet of two rows are rows. If $u$ and $v$ are rows, then $\het(v(t))-\het(u(t))$ does not depend on $t$, by Lemma~\ref{lem:row}.

First suppose that $u(t)\le v(t)\le u(t)\delta$ for all $t$. We show that $v$ is like $u$, by induction on $n=\het(v(0))-\het(u(0))$. Let $w(t)=u(t)\vee v(t-1)$. This is a row with $u(t)\le w(t)\le v(t)$ for all $t$. If $w=u$, then $u(t)\le v(t)\le u(t+1)$, so either $v=u$, or $v(t)=u(t+1)$ for all $t$. In both cases $v$ is like $u$. If $w=v$, then $v(t)=u(t)\vee v(t-1)\le u(t-1)\delta$, and $v$ is like $u$ by Lemma~\ref{lem:step}. Otherwise the induction hypothesis applies to the pairs $(u,w)$ and $(w,v)$.

Now let $u$ and $v$ be any two rows. By (G2) and the periodicity of rows there are integers $n,m$ with $u(t)\delta^{-n}\le v(t)\le u(t)\delta^m$ for all $t$. We may replace $u$ by $t\mapsto u(t)\delta^{-n}$. So we may assume that $u(t)\le v(t)\le u(t)\delta^m$ for all $t$, with some $m\ge0$. We use induction on $m$. For $m=0$ we have $u=v$. If $m\ge1$, then $w(t)=v(t)\wedge u(t)\delta$ defines a row. It is like $u$ by the first part. Moreover $w(t)\le v(t)\le w(t)\delta^{m-1}$, so $v$ is like $w$ by the induction hypothesis.
\end{proof}

By Lemma~\ref{lem:local}(i), a row is not both steady and twisted. So the following definition makes sense.

\begin{definition}\label{def:color}
We define $k\colon G\to\{0,1,2\}$ as follows. If $a\in G$ has a direction and its rows are twisted, then $k(a)=2$. If $a$ has a direction and its rows are steady, then $k(a)$ is the class of their labels. In all other cases $k(a)=0$.
\end{definition}

\begin{lemma}\label{lem:different}
Let $\{a,b,c\}$ be a triangle such that $x$ has direction $i$ and $y$ has direction $j$. Suppose that the rows of $a$ are all steady or all twisted, and that the same holds for $b$. Then $k(a)\ne k(b)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:types}(d), $i\ne j$. For $p\in\Z^4$ let $\alpha_p=F(p)^{-1}F(p+e_i)$ and $\beta_p=F(p)^{-1}F(p+e_j)$. These are atoms with
\begin{equation}\label{eq:square}
 \alpha_p\beta_{p+e_i}=F(p)^{-1}F(p+e_i+e_j)=\beta_p\alpha_{p+e_j}\le\delta .
\end{equation}
Consider the rows $u(t)=F(p+te_i)$ and $v(t)=F(p+e_j+te_i)$ of $a$. Since $e_i+e_j\le\one$, they satisfy the assumption of Lemma~\ref{lem:step}, with $y(t)=\beta_{p+te_i}$. In the same way we can apply this lemma to the rows $F(p+te_j)$ and $F(p+e_i+te_j)$ of $b$.

Suppose that the rows of $a$ and $b$ are steady. By Lemma~\ref{lem:step}(a) we have $\beta_{p+e_i}=\beta_p$ and $\alpha_{p+e_j}=\alpha_p$. So \eqref{eq:square} gives $\alpha_p\beta_p=\beta_p\alpha_p\le\delta$. By Lemma~\ref{lem:local}(iii), $k(a)\ne k(b)$.

Suppose that the rows of $a$ and $b$ are twisted. By Lemma~\ref{lem:step}(b) we have $\alpha_{p+e_j}=\alpha_p$ and $\beta_{p+e_i}=\beta_p$ for all $p$. So again $\alpha_p\beta_p=\beta_p\alpha_p\le\delta$ for all $p$. Let $x=\alpha_0$ and $y=\beta_0$. We have $\alpha_{e_i}=\tau(x)$, $\beta_{e_i}=y$, $\alpha_{e_j}=x$ and $\beta_{e_j}=\tau(y)$. So the pairs $(x,y)$, $(\tau(x),y)$ and $(x,\tau(y))$ all have the property in Lemma~\ref{lem:local}(iii), which contradicts Lemma~\ref{lem:local}(iv).

In the remaining case exactly one of $k(a)$ and $k(b)$ is equal to $2$.
\end{proof}

\section{Rows at two branches}\label{sec:finite}

To prove Theorem~\ref{thm:F4} it remains to show that certain rows are steady or twisted.

\begin{proposition}\label{prop:pattern}
Let $\{a,b,c\}$ be a triangle such that the vector of $a$ has direction $i$. Then there is $p\in\Z^4$ such that the row $t\mapsto F(p+te_i)$ of $a$ is steady or twisted.
\end{proposition}

We first describe the finite computation. For $x\in P$ let $\rk(x)=\het(x)$ be its rank, and for $x,y\in P$ put
\[
 y\bs x=y^{-1}(y\vee x)\in P .
\]
We define two finite directed graphs.

The vertices of $\Gamma_1$ are the pairs $(\alpha,X)$ where $\alpha$ is an atom and $X$ is a set of five atoms $x\le\partial\alpha$ with the following property: there are at least two elements $q\le\partial\alpha$ of rank $2$ in $P$ for which at least three elements of $X$ are less than $q$. There is an arrow from $(\alpha,X)$ to a vertex $(\beta,X')$ if $\beta\not\le\partial\alpha$, $\rk(\beta\vee x)=2$ for all $x\in X$, and $X'=\{\beta\bs x:x\in X\}$.

The vertices of $\Gamma_2$ are the quadruples $(\alpha,\zeta,x,y)$ of atoms with $x\le\partial\alpha$ and $y\le\partial\zeta$ such that $xy\le\partial\alpha$ does not hold. For each vertex and each $\beta\in\{\alpha,\tau(\alpha)\}$ let $\eta=x\bs\beta$. If
\[
 \rk(\beta\vee x)=2,\qquad\eta\not\le\partial\zeta,\qquad\rk(\eta\vee y)=2,
\]
and if $(\beta,\eta,\beta\bs x,\eta\bs y)$ is a vertex, then there is an arrow from $(\alpha,\zeta,x,y)$ to this vertex.

\begin{lemma}\label{lem:graphs}
\begin{itemize}
\item[(v)] If an arrow $(\alpha,X)\to(\beta,X')$ of $\Gamma_1$ lies on a closed directed walk, then $\beta\in\{\alpha,\tau(\alpha)\}$.
\item[(vi)] Let $\alpha,\beta,\varepsilon$ be atoms such that either $\beta=\alpha$ and $\varepsilon=\tau(\beta)$, or $\beta=\tau(\alpha)$ and $\varepsilon=\beta$. Then there are at most four atoms $x$ for which $\Gamma_2$ contains two consecutive arrows
\[
 (\alpha,\zeta,x,y)\to(\beta,\zeta',x',y')\to(\varepsilon,\zeta'',x'',y'')
\]
that both lie on closed directed walks.
\end{itemize}
\end{lemma}

This is checked by the program of Section~\ref{sec:program}. The graph $\Gamma_1$ has $684$ vertices and $1728$ arrows, of which $1368$ lie on closed walks. The graph $\Gamma_2$ has $20\,988$ vertices and $12\,936$ arrows, of which $1608$ lie on closed walks. An arrow lies on a closed walk if and only if both of its ends are in the same strongly connected component, so both statements can be read off from the components.

\begin{proof}[Proof of Proposition~\ref{prop:pattern}]
Name the indices as in Lemma~\ref{lem:types}(b). The elements $a$ and $b$ commute with $c$ and with an element that is apart from $c$, and the classes of $(a,b)$ are $\{i\},\{j\},\{k,l\}$. The elements $a$ and $c$ commute with $b$ and with an element that is apart from $b$, and the classes of $(a,c)$ are $\{i\},\{k\},\{j,l\}$. By Lemma~\ref{lem:branch}, used for $(a,b)$ and for $(a,c)$, there are points $p',p''\in\Z^4$ such that there are branches of type $(i,j)$ at all points of $p'+\Z e_i+\Z e_j+\Z\one$ and branches of type $(i,k)$ at all points of $p''+\Z e_i+\Z e_k+\Z\one$. Here we use the same $N$ for both, which is possible because branches remain branches if $N$ is replaced by a multiple. The vectors $e_i,e_j,e_k,\one$ form a basis of $\Z^4$. So there is a common point $p$ of these two sets. Let $(w_1,z_1)$ and $(w_2,z_2)$ be branches of type $(i,j)$ and $(i,k)$ at $p$.

\emph{Rays.} Let $v\in G$ be $i$-ready. A \emph{ray} at $v$ is a pair $(w,z)$ of $i$-ready elements with $v<w<z$, $\het(w)=\het(v)+1$, $\het(z)=\het(v)+2$ and
\[
 w\le T_i^{-1}v\delta,\qquad z\le T_i^{-1}w\delta,\qquad z\not\le T_i^{-1}v\delta .
\]
Here $T_i^{-1}$ is the inverse of $T_i$ on the set of $i$-ready elements. If $(w,z)$ is a ray at $v$, then $(T_iw,T_iz)$ is a ray at $T_iv$. The following five pairs are rays at $F(p)$:
\[
 (w_1,z_1),\quad(w_2,z_2),\quad\text{and}\quad(F(p+e_m),F(p+2e_m))\ \text{ for }m\in\{j,k,l\}.
\]
For the first two this is Lemma~\ref{lem:escape}. For the other three it follows from Proposition~\ref{prop:grid}, because $T_i^{-1}F(q)\delta=F(q+\one-e_i)$. The first entries of these rays are five different elements. To see this, note that $w_1,w_2\notin\cF$, and that $w_1<F(p+e_k+e_l)$ and $w_2<F(p+e_j+e_l)$. If $w_1=w_2$, then $w_1\le F(p+e_k+e_l)\wedge F(p+e_j+e_l)=F(p+e_l)$, and by comparing heights $w_1=F(p+e_l)\in\cF$, a contradiction.

\emph{Labels.} For $n\ge0$ let $v_n=T_i^nF(p)=F(p+ne_i)$, let $\alpha_n=(T_i^{-1}v_n)^{-1}v_n$, and let $X_n$ be the set of the atoms $v_n^{-1}w$ for the first entries $w$ of the five rays $(T_i^nw_1,T_i^nz_1),\dots$ at $v_n$. The atoms $\alpha_1,\alpha_2,\dots$ are the labels of the row $t\mapsto F(p+te_i)$ for $t\ge0$. We have $\partial\alpha_n=v_n^{-1}(T_i^{-1}v_n\delta)$. So $x\le\partial\alpha_n$ for all $x\in X_n$. By Lemma~\ref{lem:T}(c), $v_{n+1}\not\le T_i^{-1}v_n\delta$, that is, $\alpha_{n+1}\not\le\partial\alpha_n$.

Let $w$ be the first entry of a ray at $v_n$. Then $v_{n+1}=T_iv_n\not\le w$, since $w\le T_i^{-1}v_n\delta$. So $w<v_{n+1}\vee w\le T_iw$, and hence
\begin{equation}\label{eq:sq}
 v_{n+1}\vee w=T_iw .
\end{equation}
With $x=v_n^{-1}w$ and $\beta=\alpha_{n+1}$ this says that $\beta\vee x=v_n^{-1}T_iw$. So $\rk(\beta\vee x)=2$, and
\begin{equation}\label{eq:move}
 v_{n+1}^{-1}T_iw=\beta\bs x,\qquad w^{-1}T_iw=x\bs\beta .
\end{equation}

\emph{A closed walk in $\Gamma_1$.} The two elements $q_1=F(p)^{-1}F(p+e_k+e_l)$ and $q_2=F(p)^{-1}F(p+e_j+e_l)$ are different, have rank $2$, and satisfy $q_1,q_2\le\partial\alpha_0$. The element $q_1$ is greater than the three elements of $X_0$ that belong to $w_1$, $F(p+e_k)$ and $F(p+e_l)$, and $q_2$ is greater than those that belong to $w_2$, $F(p+e_j)$ and $F(p+e_l)$. So $(\alpha_0,X_0)$ is a vertex of $\Gamma_1$. Applying $T_i^n$ we see that $(\alpha_n,X_n)$ is a vertex for all $n\ge0$. By \eqref{eq:move} there is an arrow from $(\alpha_n,X_n)$ to $(\alpha_{n+1},X_{n+1})$. On $i$-ready elements $T_i^N$ is the left multiplication by $m_{e_i}$, which does not change labels. So $(\alpha_{n+N},X_{n+N})=(\alpha_n,X_n)$, and these arrows form a closed walk. By Lemma~\ref{lem:graphs}(v), $\alpha_{n+1}\in\{\alpha_n,\tau(\alpha_n)\}$ for all $n\ge0$.

\emph{Five closed walks in $\Gamma_2$.} Let $(w,z)$ be one of the five rays at $v_0$ and write $(w_{(n)},z_{(n)})=(T_i^nw,T_i^nz)$ for the corresponding ray at $v_n$. Put
\[
 \zeta_n=(T_i^{-1}w_{(n)})^{-1}w_{(n)},\qquad x_n=v_n^{-1}w_{(n)},\qquad y_n=w_{(n)}^{-1}z_{(n)} .
\]
The three conditions in the definition of a ray say that $x_n\le\partial\alpha_n$, that $y_n\le\partial\zeta_n$, and that $x_ny_n\le\partial\alpha_n$ does not hold. So $(\alpha_n,\zeta_n,x_n,y_n)$ is a vertex of $\Gamma_2$. Let $\beta=\alpha_{n+1}$. By \eqref{eq:move}, $x_{n+1}=\beta\bs x_n$, and $\zeta_{n+1}=x_n\bs\beta$. As above, $\zeta_{n+1}\not\le\partial\zeta_n$ by Lemma~\ref{lem:T}(c), and $z_{(n)}\le T_i^{-1}w_{(n)}\delta$ implies that $T_iw_{(n)}\vee z_{(n)}=T_iz_{(n)}$. So $\rk(\zeta_{n+1}\vee y_n)=2$ and $y_{n+1}=\zeta_{n+1}\bs y_n$. Hence there is an arrow in $\Gamma_2$ from $(\alpha_n,\zeta_n,x_n,y_n)$ to $(\alpha_{n+1},\zeta_{n+1},x_{n+1},y_{n+1})$, and these arrows form a closed walk of length $N$.

\emph{Conclusion.} By Lemma~\ref{lem:local}(i), exactly one of $\alpha_{n+1}=\alpha_n$ and $\alpha_{n+1}=\tau(\alpha_n)$ holds for each $n\ge0$. Suppose that both cases occur. Since the sequence is periodic, there is $n$ such that one of the equations holds for $n$ and the other one for $n+1$. Then the triple $(\alpha_n,\alpha_{n+1},\alpha_{n+2})$ is as in Lemma~\ref{lem:graphs}(vi). The five rays give five different atoms $x_n$, and for each of them two consecutive arrows on a closed walk in $\Gamma_2$. This contradicts Lemma~\ref{lem:graphs}(vi). So the same equation holds for all $n\ge0$, and by periodicity the row $t\mapsto F(p+te_i)$ is steady or twisted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:F4}]
We show that the map $k$ of Definition~\ref{def:color} is a coloring. Let $(a_D)$ be a hexagonal family in $G$ and let $D\ne E$ be short diagonals that do not cross. Choose a third diagonal $E'$ that crosses neither of them. By Lemma~\ref{lem:short}, $\{a_D,a_E,a_{E'}\}$ is a triangle in which the vectors of $a_D$ and $a_E$ have directions. By Proposition~\ref{prop:pattern}, both $a_D$ and $a_E$ have a row that is steady or twisted. By Lemma~\ref{lem:allrows} the rows of $a_D$ are all steady or all twisted, and so are those of $a_E$. By Lemma~\ref{lem:different}, $k(a_D)\ne k(a_E)$.
\end{proof}

This completes the proof of Theorem~\ref{thm:main}.

\section{The program}\label{sec:program}

The program \file{check.py} is an ancillary file of this paper on Hexagon, and the \TeX{} source contains it in full. It needs only Python~3.8 or later, uses exact integer arithmetic and runs in a few seconds with the command \file{python3 check.py}. Its SHA-256 value is
\begin{center}\footnotesize\file{9cd676625dd1d7ed5adbe9897ab968510f44b52c34d32dbc0b81f10a7aae8767}\end{center}

The first part constructs $W$ as a group of permutations of $48$ roots, computes the length $\ell$, and lists the $105$ elements of $P$, which have ranks $0,1,2,3,4$ in $1,24,55,24,1$ cases. It checks that $P$ is a lattice and that $\tau^6=1$ on $P$. Then it checks the statements (i)--(iv) of Lemma~\ref{lem:local} for all atoms and pairs, constructs the graphs $\Gamma_1$ and $\Gamma_2$, and verifies Lemma~\ref{lem:graphs} by computing their strongly connected components. A separately written program reproduced the ranks, the lattice property, the numbers of vertices and arrows, and the statements (i)--(vi). The second part does the calculations with matrices in the proof of Lemma~\ref{lem:H4family}. It checks the relations of $A[H_4]$, the nine equations \eqref{eq:quadratic}, that the $21$ pairs of matrices for noncrossing diagonals commute, and that the $15$ pairs for crossing diagonals do not.

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The second statement of Theorem~\ref{thm:main} has been checked in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a00585}). The formal statement defines $A[F_4]$ and $A[H_4]$ as the groups with four generators and the six relations given in the introduction. It asserts that there are no subgroups $U\le A[F_4]$ and $V\le A[H_4]$ of finite index with $U\cong V$. It has no hypotheses. The proof uses only the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and all finite computations that it needs are carried out inside Lean. The first statement of Theorem~\ref{thm:main} is not stated as a theorem there, but Lemma~\ref{lem:transfer}, Proposition~\ref{prop:H4} and Theorem~\ref{thm:F4}, from which it follows directly, are part of the formal proof.

The argument given here is the one of the formal proof, with some changes. The formal proof does not cite Bessis or the general theory of Garside groups. It constructs the dual structure of $A[F_4]$ from explicit tables. The proofs of Lemma~\ref{lem:theta} and Proposition~\ref{prop:grid} are organized differently. The formal proof uses a graph that is slightly different from $\Gamma_2$, so the version of Lemma~\ref{lem:graphs}(vi) stated here has not been checked in Lean, but only as described in Section~\ref{sec:program}. The remarks about the classification in the introduction have not been formalized. The files are available at \url{https://coldharvest.io/run/95}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) wrote a note that suggested an obstruction to commensurability, which depended on an unproved lemma. The proof given here does not use it.
\item GPT-6.3 Astra, given that note, wrote and criticized a first proof in run 95 of ColdHarvest, a public record of AI attempts on open problems. That proof is on the page of the run. It is different from the one given here, and it relies on several published theorems.
\item While formalizing the result in Lean, GPT-6.3 Astra found the proof by colorings and wrote it for the quotients of the pure Artin groups by their centers. Claude Fable 5.2 (Anthropic) judged that this statement was different from the problem.
\item Claude Opus 5.6 (Anthropic) adapted the formal proof to the groups $A[F_4]$ and $A[H_4]$ themselves. GPT-6.3 Astra compared the resulting formal statement with the problem and judged that it matches.
\item Claude Opus 5.6 wrote the proof given here from the formal proof, wrote \file{check.py}, and drafted the text of this paper. GPT-6.3 Astra checked the draft and repeated the finite computations.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proof.

\subsection*{Earlier work}
The closest earlier results that we know of are those of Cumplido and Paris~\cite{CP} and Soroko~\cite{Sor}, discussed in the introduction. We found no earlier answer to Problem 21.128 in searches through December 24, 2026, but those searches were not exhaustive. The edition of the Kourovka Notebook dated December 14, 2026 lists the problem without a solution. We would be glad to hear of any work that we missed.

% The program, written out when this file is compiled.

\end{document}